\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Complete Alexander neighbors and their possible breadths},
  pdfauthor={GPT-6.3-Astra and Yao Liu},pdfsubject={Knot theory, MSC 57K10}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\ov}{\overline}
\newcommand{\br}{\operatorname{br}}
\newcommand{\site}{https://liuyao12.github.io/geometric-tree-search/research/knot-classifier/learned-reidemeister/}
\title{Complete Alexander neighbors and their possible breadths}
\author{GPT-6.3-Astra \quad Yao Liu\thanks{GPT-6.3-Astra, running in
OpenAI Codex, developed the proofs and drafted
the manuscript. Yao Liu directed the project and is the submitting contributor.}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a knot with nontrivial Alexander polynomial whose distance-one
neighbors realize every Alexander polynomial, answering a question of
Nakanishi and Okada recorded by Wright. We determine all positive breadths
of Alexander polynomials of such knots. They are the even integers at least
four, or at least six if the polynomial is required to be monic. Every
allowed breadth occurs at unknotting number one. The construction combines
an integral Chinese remainder argument with Nakanishi's realization theorem.
For the converse we prove that a complete Alexander neighbor has determinant
one and that its Alexander polynomial has no self-reciprocal irreducible
factor over the rationals or over any finite prime field.
\end{abstract}

\section{The fixed knot problem}
For knots in $S^3$, let $d_G$ denote the minimum number of crossing
changes needed to pass from one knot to the other, with arbitrary
isotopies allowed. Write $u(K)$ for the distance to the unknot.
In $\Lambda=\Z[t,t^{-1}]$ use the involution $\ov t=t^{-1}$.
We normalize Alexander polynomials by
$\ov{\Delta}=\Delta$ and $\Delta(1)=1$.

Following Wright \cite[Definition 1.1]{W}, a knot $K$ is a
\emph{complete Alexander neighbor} if, for each normalized Alexander
polynomial $Q$, some knot $J$ satisfies
\[
 d_G(K,J)=1 \qquad\text{and}\qquad \Delta_J=Q.
\]
The knot $K$ stays fixed. Its diagram and the crossing to be changed
may depend on $Q$. Sakai and Kondo \cite{S,Ko} showed that every normalized
symmetric integral Laurent polynomial occurs at unknotting number one.
In particular the unknot is a complete Alexander neighbor. Kawauchi
\cite[Corollary 5.2]{Ka} realized pairs of distinct polynomials at distance
one when one is of slice type, allowing both knots to vary. Nakanishi and
Okada \cite[p.~1017]{NO} asked whether a fixed knot with nontrivial polynomial
can realize all targets, as recorded in \cite[Question 1.2]{W}.

The \emph{breadth} $\br P$ is the highest exponent minus the lowest.
We call $P$ monic if its leading coefficient has absolute value one.
\begin{theorem}\label{main}
The positive breadths of Alexander polynomials of complete Alexander
neighbors are exactly $4,6,8,10,\ldots$. With the additional requirement
of monicity they are exactly $6,8,10,\ldots$. In both cases every listed
breadth occurs for a knot of unknotting number one.
\end{theorem}

\section{Constructing all the examples}
The examples of least positive breadth in the two assertions are
\[
 9-4(t^2+t^{-2})\qquad\text{and}\qquad
 (t^3-t+1)(t^{-3}-t^{-1}+1).
\]
In fact, every knot of unknotting number one with either polynomial works.

\begin{proposition}\label{split}
Suppose $u(K)=1$ and $P=\Delta_K=F\ov F$ with
$(F,\ov F)=\Lambda$. Then $K$ is a complete Alexander neighbor.
\end{proposition}
\begin{proof}
We use the converse in Nakanishi \cite[Proposition 5, pp.~202--203]{N}.
For this fixed $K$, let $r,m\in\Lambda$ satisfy
$r(1)=0$, $\ov m=m$ and $|m(1)|=1$. A knot related to $K$ by one
crossing change can be chosen with Alexander matrix
\[
 \begin{pmatrix}P&\ov r\\ r&m\end{pmatrix}.
\]
Its polynomial is $Pm-r\ov r$ up to normalization. Thus the main task
is to represent $-Q$ by a norm modulo $P$.

Choose $e\equiv1\pmod F$ and $e\equiv0\pmod{\ov F}$ by the Chinese
remainder theorem. Put
\[
 s=1-(1+Q)e,\qquad r=s-s(1)P.
\]
Then $r(1)=0$, and the residues of $r$ modulo $F,\ov F$ are $-Q,1$,
respectively. Those of $\ov r$ are $1,-Q$ since $\ov Q=Q$.
The product $r\ov r$ is therefore $-Q$ modulo both factors. Their ideals
are comaximal over the integers, so their intersection is $(P)$. Hence
\[
 m=\frac{Q+r\ov r}{P}\in\Lambda,\qquad \ov m=m,\qquad m(1)=1.
\]
The determinant is exactly $Q$. When $Q\ne P$ this already ensures
distance one. When $Q=P$, take $J=K\mathbin{\#}W$ for a nontrivial
unknotting-number-one knot $W$ with polynomial one \cite{Ko}. A switch in
$W$ gives $K$, and prime decomposition \cite{Sch} distinguishes $J$ from $K$.
\end{proof}

\paragraph{Breadth four.}
Take $B=t-t^{-1}$ and $F=1+2B$. Then $\ov F=1-2B$ and
\[
 BF+(1+B)\ov F=1,\qquad F\ov F=1-4B^2=9-4(t^2+t^{-2}).
\]
The same identity with $B=k(t-t^{-1})$ gives infinitely many distinct
polynomials of breadth four as $k$ ranges over the positive integers.

\paragraph{Monic examples of breadth $2d$ for every $d\ge3$.}
Write $F^*=t^d\ov F$ for a polynomial of degree $d$ with nonzero
constant coefficient. Since $t$ is a unit, we may check comaximality
using $F^*$.
\begin{itemize}
\item If $d=2m+1$ is odd, take $F=t^{2m+1}-t^m+1$. The difference
$F-F^*=t^m(t-1)$ puts $t-1$ in the ideal. Since $F(1)=1$ the ideal
contains $1$.
\item In degree four take $F=t^4+t-1$. Now $F+F^*=t(t^2+1)$ and
$F\equiv t\pmod{t^2+1}$, again giving the unit ideal.
\item For an even $d\ge6$, substitute $t^2$ for $t$ in a construction
of degree $d/2$. This substitution preserves the B\'ezout identity and
commutes with the involution. Induction covers all remaining degrees.
\end{itemize}
In each case $F(1)=1$, and both end coefficients have absolute value
one. Thus $F\ov F$ is normalized and monic of breadth $2d$. Apply
Sakai and Kondo \cite{S,Ko} to choose $K$ and then Proposition~\ref{split}.
This proves the existence assertions of Theorem~\ref{main}.

\section{A local obstruction to a single crossing change}
Write $z=t+t^{-1}$ and $\Delta_L(t)=P_L(z)$ with $P_L\in\Z[z]$.
This expression exists by the recurrence for $t^j+t^{-j}$.
For a genus-$g$ Seifert matrix $V$ of $L$ set
\[
 H_L=(1-t)V+(1-t^{-1})V^{\mathsf T}
     =\frac{1-t}{t}(tV-V^{\mathsf T}).
\]
The Seifert presentation of the Alexander module \cite{Li} gives
$\det(tV-V^{\mathsf T})=t^g\Delta_L(t)$ with our normalization, so
\begin{equation}\label{det}
 \det H_L=(z-2)^g P_L(z).
\end{equation}
Over a field, at any specialization $t\ne0,1$, the nullity is independent
of the Seifert surface. Indeed it equals the dimension of the specialized
Alexander module.

For a pair of diagrams differing at a crossing, use the surfaces from
Seifert's algorithm. Their oriented smoothings agree. The surfaces differ
by a full twist in one band. In corresponding bases a twist changes
the linking of a cycle with a positive push-off by the signed product
of their algebraic passage counts through the band. Thus the matrices
differ by $\pm vv^{\mathsf T}$ for an integral column $v$, and
\begin{equation}\label{update}
 H_J=H_K\pm(2-z)vv^* ,
\end{equation}
where $*$ denotes conjugate transpose.

\begin{lemma}\label{rad}
If $K$ has a neighbor with Alexander polynomial one, then every singular
specialization of $H_K$ over a field with $t\ne0,1$ has nullity one.
\end{lemma}
\begin{proof}
For the crossing leading to that neighbor, the new matrix is invertible
by \eqref{det}, since $z-2=(t-1)^2/t$. Apply \eqref{update} and
invariance of the nullity.
\end{proof}

\begin{lemma}\label{local}
Let $R$ be a discrete valuation ring with an involution (possibly the
identity) preserving its normalized valuation $\nu$. Specialize $t$ to a unit $a$ with $\ov a=a^{-1}$ and
$a-1$ a unit. Suppose that the reduction of $H_K(a)$ has nullity one.
For $d_G(K,J)=1$ and any positive integer $h$,
\[
 \nu(\Delta_K(a))\ge h,\quad \nu(\Delta_J(a))<h
 \quad\Longrightarrow\quad \nu(\Delta_J(a))\text{ is even},
\]
where $\nu(0)=+\infty$.
\end{lemma}
\begin{proof}
Use the surfaces in \eqref{update}. Lift a basis of a complement to
the residual radical and a basis of the radical. The first block $C$
is invertible over $R$. Eliminating the last column and its conjugate row
by congruence gives $C\oplus b$. Congruence changes the determinant
by a unit, so \eqref{det} yields $\nu(b)\ge h$.
Modulo the $h$th power of the maximal ideal we may replace $b$ by zero.
Writing $w$ for the transformed column, the determinant of the updated
matrix in this basis is then congruent to
\[
 \pm(2-a-a^{-1})\det(C)\,w_{2g}\ov{w_{2g}} .
\]
Indeed only the last diagonal cofactor of $C\oplus0$ can be nonzero,
and terms using two columns of a rank-one update vanish. Both prefactors
are units. If the valuation is less than $h$, it equals $2\nu(w_{2g})$.
Equation~\eqref{det} finishes the proof.
\end{proof}

\section{Reciprocal factors and the lower bounds}
Call an irreducible Laurent polynomial self-reciprocal if it is associated
to its image under the involution.
\begin{theorem}\label{necessary}
If $K$ is a complete Alexander neighbor, then $\Delta_K$ has no
self-reciprocal irreducible factor in $\Q[t,t^{-1}]$ or, after reduction,
in $\F_p[t,t^{-1}]$ for any prime $p$. In particular
$\Delta_K=F\ov F$ in $\Lambda$ and $|\Delta_K(-1)|=1$.
\end{theorem}
\begin{proof}
For every prime $p$ the polynomial
\[
 Q_p=\Delta_K+p(t+t^{-1}-2)
\]
is symmetric and takes value one at $1$. It must therefore occur at
distance one from $K$. By Lemmas~\ref{rad} and~\ref{local} with $h=2$,
we obtain a contradiction whenever we can evaluate in a discrete
valuation ring as in Lemma~\ref{local} with
\begin{equation}\label{criterion}
 \nu(p)=1,\qquad \nu(\Delta_K(a))\ge2 .
\end{equation}
Indeed $Q_p(a)$ then has valuation one.

\smallskip\noindent\emph{Characteristic zero.}
Suppose a self-reciprocal irreducible factor has root $a$. Neither $1$
nor $-1$ is a root, since $\Delta_K(1)=1$ and $\Delta_K(-1)$ is odd.
Inversion of $a$ defines a nonidentity automorphism $\sigma$ of
$E=\Q(a)$. Extend $\sigma$ to an automorphism $\tau$ of the normal
closure $M/\Q$. By Chebotarev \cite[Theorem 28.9]{C}, choose a rational
prime $p$ unramified in $M$ and a prime $\mathfrak P$ above it with
Frobenius $\tau$. Conjugating the prime selects the required representative
of the Frobenius class. Exclude the finitely many primes at which
$a$ or $a-1$ fails to be a unit.
Since $\tau$ preserves $\mathfrak P$, the involution $\sigma$ preserves
the prime $\mathfrak P\cap\mathcal O_E$. Localizing $\mathcal O_E$
there gives the required ring. It satisfies \eqref{criterion} since
$p$ is unramified and $\Delta_K(a)=0$.

Gauss's lemma now pairs all irreducible factors of $\Delta_K$ over
$\Z$ with their distinct reciprocals of the same multiplicity. There is
no content since $\Delta_K(1)=1$. Hence $\Delta_K=F\ov F$ up to a
unit $\pm t^j$. Symmetry forces $j=0$ and evaluation at $1$ fixes the
positive sign.

\smallskip\noindent\emph{Finite fields.}
Let $\alpha$ be a root of a self-reciprocal irreducible factor modulo
$p$. It is nonzero and distinct from $1$. Inversion on $\alpha$ defines
an automorphism of $k=\F_p(\alpha)$ of order one or two. Both $F$ and
$\ov F$ vanish at $\alpha$ since one does and this automorphism interchanges
their values.

Let $R$ be the ring of integers of the unramified extension of $\Q_p$
with residue field $k$. Lift the automorphism to $R$ and let $a$ be
the unique lift of $\alpha$ satisfying $a^{|k|-1}=1$
\cite[Chapters I--II]{Se}. Uniqueness gives $\ov a=a^{-1}$.
Both factors of $\Delta_K(a)$ lie in $pR$, giving \eqref{criterion}.
This also covers $\alpha=-1$ for odd $p$, with the identity involution.
Thus no prime divides $\Delta_K(-1)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Symmetry makes the breadth even. Wright \cite[Corollary 1.4]{W}
excluded breadth two. Here it also follows at once from
$P_K(z)=1+c(z-2)$ and $|1-4c|=1$, which force $c=0$.

In breadth four write $P_K(z)=1+(z-2)(cz+d)$ with $c\ne0$.
Since $P_K(-2)\equiv1\pmod4$ and $|P_K(-2)|=1$, we have $d=2c$.
Thus $P_K(z)=1+c(z^2-4)$. If the polynomial is monic, $c=\pm1$,
and in characteristic two
\[
 t^2\Delta_K(t)=(t^2+t+1)^2 .
\]
The quadratic is irreducible and self-reciprocal over $\F_2$,
contradicting Theorem~\ref{necessary}.
\end{proof}

\paragraph{A finite distance calculation.}
Lemma~\ref{local} also applies without completeness. For $5_2$ and
$9_{22}$ the polynomials in $z$ are $2z-3$ and $z^3-5z^2+7z-1$
\cite{KI}. Work over the unramified quadratic extension of $\Z_{13}$
with $a+a^{-1}=86$. The quadratic $T^2-86T+1$ is irreducible modulo
$13$ since its discriminant reduces to the nonsquare $8$.
Conjugation exchanges the roots. The two polynomial values reduce to
$0$ and $65$ modulo $169$. The first determinant has a simple residual
zero as a function of $t$ by \eqref{det}, since $2(1-a^{-2})$ is a unit.
Its residual nullity is one, as higher corank would make every cofactor
zero. Lemma~\ref{local} rules out one switch. Each knot unknots in one
switch, so $d_G(5_2,9_{22})=2$ for either hand. The
\href{\site moon-table.html?scope=local-exact\&q=5_2\%209_22\#catalogue}{companion catalogue}
gives the two geometric witnesses found by Geometrically Constrained
Tree Search \cite{gcts}. The breadth results use no computational search.

\paragraph{Remaining question.}
Proposition~\ref{split} uses a single integral factorization with
comaximal factors. Theorem~\ref{necessary} tests reciprocal factors
separately in each characteristic. For knots of unknotting number one,
are these necessary conditions sufficient?

\end{document}